\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{cb7dda3eb28125e4c664e8cdf8c3f0c325a82f027357a2203d32ae1be619b19a}

\newcommand{\N}{\mathbb N}
\newcommand{\W}{\mathcal W}
\newcommand{\bits}{\beta}
\newcommand{\enc}[1]{\langle#1\rangle}
\newcommand{\prog}[1]{\pi_{#1}}
\newcommand{\SAT}{\mathrm{SAT}}
\newcommand{\Pc}{\mathrm{P}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\EXP}{\mathrm{EXP}}
\newcommand{\Kt}{\mathrm{Kt}}
\newcommand{\sv}{\mathrm{sv}}

\title{Levin's universal search, the time hierarchy and undecidability on Mathlib multi-stack Turing machines}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Universal search, time hierarchy and undecidability on Mathlib machines}

\hypersetup{
  pdftitle={Levin's universal search, the time hierarchy and undecidability on Mathlib multi-stack Turing machines},
  pdfauthor={Yifeng Li},
  pdfsubject={On the finite multi-stack Turing machines of Mathlib we prove Levin's universal search: every polynomial-time verifier has a sound searcher at most polynomially slower than every other machine at finding accepted witnesses. Such a searcher for satisfiability runs in polynomial time on all satisfiable formulas if and only if P = NP, and P = NP holds if and only if every satisfiable formula has a satisfying assignment whose Kt complexity given the formula is logarithmic in its length, with one constant for all formulas. We also prove a time hierarchy with errors at infinitely many lengths, undecidability of halting and busy beaver dominance for stack programs, and NP-completeness of satisfiability. All statements are proved in Lean 4.},
  pdfkeywords={Levin's universal search, P versus NP, time-bounded Kolmogorov complexity, time hierarchy, halting problem, busy beaver, Cook-Levin theorem, Turing machines, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
On the finite multi-stack Turing machines of Mathlib we prove Levin's universal search: every polynomial-time verifier has a sound searcher at most polynomially slower than every other machine at finding accepted witnesses. Such a searcher for satisfiability runs in polynomial time on all satisfiable formulas if and only if $\Pc=\NP$, and $\Pc=\NP$ holds if and only if every satisfiable formula has a satisfying assignment whose $\Kt$ complexity given the formula is logarithmic in its length, with one constant for all formulas. We also prove a time hierarchy with errors at infinitely many lengths, undecidability of halting and busy beaver dominance for stack programs, and NP-completeness of satisfiability. All statements are proved in Lean~4.
\end{abstract}


This note registers the theorems of batch \texttt{B0001} of \cite{clarelab2026math}. They concern
Levin's universal search, the relation between $\Pc$ and $\NP$, a time hierarchy and the halting
problem on the finite multi-stack Turing machines of Mathlib. Each theorem below states exactly what
its Lean statement states.

\section{Statements}\label{sec:statements}

We write $\W$ for the set of finite words over $\{0,1\}$ (identified with the Booleans), $|x|$ for
the length of $x\in\W$, $\N[X]$ for the polynomials with coefficients in $\N$, and $\lfloor\log_2
n\rfloor$ for the integer binary logarithm, with $\lfloor\log_2 0\rfloor=0$. A language is a
predicate on $\W$.

\emph{Machines.} A \emph{machine} is a finite multi-stack Turing machine in the sense of Mathlib
(\texttt{Turing.FinTM2}): finitely many stacks, function labels and internal states, a finite
alphabet on the input stack, a distinguished input stack and output stack, together with
identifications of the input alphabet with an alphabet $\Gamma_0$ and of the output alphabet with an
alphabet $\Gamma_1$. It \emph{outputs $y$ on $x$ within $t$ steps} if, started with $x$ on the input
stack and all other stacks empty, it reaches within at most $t$ steps the halting configuration of
Mathlib whose output stack holds $y$, whose other stacks are empty and whose internal state is the
initial one (\texttt{Turing.TM2OutputsInTime}). A \emph{binary machine} has
$\Gamma_0=\Gamma_1=\{0,1\}$. A language $L$ lies in \emph{time $T\colon\N\to\N$} if some binary
machine outputs on every $x$ the one-letter word $1$ if $L(x)$ holds and $0$ otherwise within
$T(|x|)$ steps; $L\in\Pc$ if $L$ lies in time $n\mapsto q(n)$ for some $q\in\N[X]$; $L\in\EXP$ if
$L$ lies in time $n\mapsto 2^{k(n+1)^k}$ for some $k\in\N$. A map $f\colon\W\to\W$ is
\emph{polynomial-time computable} if some binary machine and some $q\in\N[X]$ make the machine output
$f(x)$ on every $x$ within $q(|x|)$ steps. A \emph{polynomial-time verifier} is a map
$V\colon\W\times\W\to\{0,1\}$ such that some machine with $\Gamma_0=\{0,1\}\sqcup\{0,1\}$ and
$\Gamma_1=\{0,1\}$ and some $q\in\N[X]$ make the machine output the one-letter word $V(x,y)$ on the
word $x$ followed by $y$, the letters of $x$ in the first copy and those of $y$ in the second, within
$q(|x|+|y|)$ steps. A language $L$ is in $\NP$ if there are a polynomial-time verifier $V$ and
$p\in\N[X]$ with $L(x)\iff\exists w\in\W\colon |w|\le p(|x|)\wedge V(x,w)=1$ for all $x$. A
\emph{Karp reduction} from $L_1$ to $L_2$ is a polynomial-time computable $f$ with $L_1(x)\iff
L_2(f(x))$ for all $x$; $L$ is \emph{NP-hard} if every language in $\NP$ has a Karp reduction to
$L$, and \emph{NP-complete} if moreover $L\in\NP$. We write $\Pc=\NP$ for the statement that every
language in $\NP$ lies in $\Pc$.

\emph{Satisfiability.} A formula $\varphi$ is a finite list of clauses, a clause a finite list of
literals $(v,b)\in\N\times\{0,1\}$; an assignment $a\colon\N\to\{0,1\}$ satisfies $(v,b)$ if
$a(v)=b$, a clause if it satisfies one of its literals and $\varphi$ if it satisfies all its clauses.
The code $\enc{(v,b)}$ is $(11)^v$ followed by $10$ if $b=1$ and by $01$ if $b=0$; a clause is coded
by the concatenation of the codes of its literals followed by $00$, and $\enc\varphi$ is the
concatenation of the codes of its clauses. $\SAT$ is the language of the words $\enc\varphi$ with
$\varphi$ satisfiable. The verifier $\sv\colon\W\times\W\to\{0,1\}$ has $\sv(x,w)=1$ if and only if
$x=\enc\varphi$ for a formula $\varphi$ satisfied by $v\mapsto w_v$, where $w_v$ is the letter of $w$
at position $v$ (counted from $0$) and $w_v=0$ for $v\ge|w|$.

\emph{Searchers.} Let $V\colon\W\times\W\to\{0,1\}$. A binary machine $U$ is \emph{sound for $V$} if
$V(x,y)=1$ whenever $U$ outputs $y$ on $x$ within some number of steps. It is a \emph{universal
searcher for $V$} if it is sound for $V$ and there is $d\in\N$ such that for every binary machine $M$
there is $c\in\N$ with the following property: whenever $M$ outputs $w$ on $x$ within $t$ steps and
$V(x,w)=1$, the machine $U$ outputs some $y\in\W$ on $x$ within some $T\le c\,(t+|x|+1)^d$ steps. A
binary machine $U$ \emph{runs in polynomial time on $\SAT$} if there is $q\in\N[X]$ such that for
every $x\in\SAT$ it outputs some $y$ on $x$ within $q(|x|)$ steps.

\begin{theorem}[Levin's universal search on Mathlib multi-stack Turing machines]\label{thm:levin}
\leavevmode
\begin{enumerate}
\item Every polynomial-time verifier $V$ has a universal searcher.
\item The verifier $\sv$ is a polynomial-time verifier.
\end{enumerate}
\end{theorem}
% Lean: B0001.R0001, B0001.SatVerifyPoly_holds (B0001/Verify.lean)

\begin{theorem}[A Levin universal searcher for satisfiability runs in polynomial time on all satisfiable formulas if and only if $\Pc=\NP$]\label{thm:poly}
\leavevmode
\begin{enumerate}
\item For every universal searcher $U$ for $\sv$: $U$ runs in polynomial time on $\SAT$ if and only
  if $\Pc=\NP$. In particular, for any two universal searchers $U,U'$ for $\sv$, $U$ runs in
  polynomial time on $\SAT$ if and only if $U'$ does.
\item $\Pc=\NP$ holds if and only if some binary machine is sound for $\sv$ and runs in polynomial
  time on $\SAT$.
\end{enumerate}
\end{theorem}
% Lean: B0001.R0002, B0001.UniversalInvariant_holds, B0001.SoundPolySearcherIff_holds (B0001/Verify.lean)

\emph{Stack programs.} A stack program is a finite list of instructions $\mathsf{halt}$,
$\mathsf{jump}\,m$, $\mathsf{push}\,k\,s\,m$ and $\mathsf{pop}\,k\,e\,\tau$ with $k,s,m,e\in\N$ and
$\tau$ a finite list in $\N$. A configuration is a program counter in $\N\cup\{\bot\}$ and stacks
$S_0,S_1,\dots$ of natural numbers. On input $e\in\N^*$ the program starts at counter $0$ with
$S_0=e$ and all other stacks empty. One step at counter $\bot$ changes nothing; at counter $n$ it
executes instruction $n$, read as $\mathsf{halt}$ if $n$ is at least the length of the program:
$\mathsf{halt}$ sets the counter to $\bot$; $\mathsf{jump}\,m$ sets it to $m$; $\mathsf{push}\,k\,s\,m$
pushes $s$ on $S_k$ and sets it to $m$; $\mathsf{pop}\,k\,e\,\tau$ sets it to $e$ if $S_k$ is empty,
and otherwise removes the top entry $s$ of $S_k$ and sets it to the entry of $\tau$ at position $s$,
or to $0$ if $s$ is at least the length of $\tau$. The program \emph{has halted after $t$ steps} if after $t$ steps
the counter is $\bot$, and \emph{with output $o\in\N^*$} if moreover $S_1=o$. Each word $p\in\W$ is read as
a stack program $\prog p$: a number is read as a run of $1$s ended by a $0$ or by the end of the word,
its value being the length of the run; a list is read as numbers each preceded by a $1$, ended by a
$0$ or by the end of the word; an instruction is read as a number, followed for $1$ by a number $m$
($\mathsf{jump}\,m$), for $2$ by numbers $k,s,m$ ($\mathsf{push}\,k\,s\,m$), for $3$ by numbers
$k,e$ and a list $\tau$ ($\mathsf{pop}\,k\,e\,\tau$), and for every other number by nothing
($\mathsf{halt}$); $\prog p$ is the list of instructions read one after the other until the word is
used up. For $x\in\W$ let $\bits(x)\in\N^*$ be $x$ with letters read as the numbers $0$ and $1$, and
let $\bits(x,y)\in\N^*$ be $\bits(x)$ followed by $y$ with the letters $0,1$ written as $2,3$. For
$o\in\N^*$ let $o^\flat\in\W$ have the letter $1$ exactly where $o$ has a nonzero entry.

\emph{Time-bounded complexity.} For $x,w\in\W$ and $k\in\N$ we write $\Kt(w\mid x)\le k$ if there
are $p\in\W$, $s\in\N$ and $o\in\N^*$ with $|p|+s\le k$ such that $\prog p$ on input $\bits(x)$ has
halted after $2^s$ steps with output $o$ and $o^\flat=w$.

\begin{theorem}[Satisfying assignments of logarithmic Kt complexity]\label{thm:kt}
There is $c\in\N$ such that every $x\in\SAT$ has some $w\in\W$ with $\sv(x,w)=1$ and
$\Kt(w\mid x)\le c(\lfloor\log_2|x|\rfloor+1)$, if and only if $\Pc=\NP$.
\end{theorem}
% Lean: B0001.R0003 (B0001/Verify.lean)

\emph{Search problems and Levin reductions.} A search problem is a pair $A=(V,p)$ of a map
$V\colon\W\times\W\to\{0,1\}$ and $p\in\N[X]$; $w$ is an \emph{$A$-witness} for $x$ if $|w|\le
p(|x|)$ and $V(x,w)=1$, and $x$ is a yes-instance of $A$ if it has one. A word $c$ \emph{computes}
$f\colon\W\to\W$ in time $q\in\N[X]$ if for every $x$ the program $\prog c$ on input $\bits(x)$ has
halted after $q(|x|)$ steps with output $\bits(f(x))$, and it computes $g\colon\W\times\W\to\W$ in time
$q$ if for all $x,y$ the program $\prog c$ on input $\bits(x,y)$ has halted after $q(|x|+|y|)$ steps
with output $\bits(g(x,y))$. The problem $A$ is \emph{polynomially solvable} if some word computes
some $F\colon\W\to\W$ in some time $q\in\N[X]$ such that $F(x)$ is an $A$-witness for every
yes-instance $x$ of $A$. A \emph{Levin reduction of size at most $k$} from $A$ to $B$ consists of
words $c_f,c_g$ with $|c_f|+|c_g|\le k$, some $q\in\N[X]$ and maps $f\colon\W\to\W$,
$g\colon\W\times\W\to\W$ such that $c_f$ computes $f$ and $c_g$ computes $g$ in time $q$, $f(x)$ is a
yes-instance of $B$ for every yes-instance $x$ of $A$, and $g(x,w)$ is an $A$-witness for $x$
whenever $w$ is a $B$-witness for $f(x)$. Let $\SAT_s$ be the search problem $(\sv,X)$.

\begin{theorem}[Levin reductions and the triangle inequality for Kt]\label{thm:red}
\leavevmode
\begin{enumerate}
\item There is $c\in\N$ such that every search problem has a Levin reduction of size at most $c$ to
  itself.
\item There is $c\in\N$ such that for all search problems $A,B,C$ and all $k_1,k_2\in\N$, Levin
  reductions of size at most $k_1$ from $A$ to $B$ and of size at most $k_2$ from $B$ to $C$ give a
  Levin reduction of size at most $c(k_1+k_2+1)^2$ from $A$ to $C$.
\item If $A$ has a Levin reduction of some size to $B$ and $B$ is polynomially solvable, then $A$ is
  polynomially solvable.
\item $\SAT_s$ is polynomially solvable if and only if $\Pc=\NP$.
\item There is $c\in\N$ such that for all $x,y,z\in\W$ and $k_1,k_2\in\N$, if $\Kt(y\mid x)\le k_1$
  and $\Kt(z\mid y)\le k_2$ then $\Kt(z\mid x)\le c(k_1+k_2+1)^2$.
\end{enumerate}
\end{theorem}
% Lean: B0001.LevinRedId_holds, B0001.LevinRedComp_holds, B0001.LevinRedTransport_holds, B0001.SatSolvableIff_holds, B0001.KtTriangle_holds (B0001/Verify.lean)

Let $D$ be the language of the words $p\in\W$ such that it is not the case that $\prog p$ on input
$\bits(p)$ has halted after $2^{|p|}$ steps with output $(1)$.

\begin{theorem}[Time hierarchy on Mathlib multi-stack Turing machines]\label{thm:hier}
\leavevmode
\begin{enumerate}
\item $D\in\EXP$.
\item Let $f\colon\W\to\{0,1\}$ and $q\in\N[X]$ be such that some binary machine outputs the
  one-letter word $f(x)$ on every $x$ within $q(|x|)$ steps. For every $N\in\N$ there is $p\in\W$
  with $|p|\ge N$ such that $f(p)=1$ if and only if $p\notin D$. In particular $D\notin\Pc$.
\item Some language in $\EXP$ is not in $\Pc$.
\end{enumerate}
\end{theorem}
% Lean: B0001.DiagLangInEXP_holds, B0001.R0005, B0001.DiagLangNotInP_holds, B0001.R0004 (B0001/Verify.lean)

A word $p$ \emph{halts on} $x\in\W$ if $\prog p$ on input $\bits(x)$ has halted after some number of
steps with some output. A map $f\colon\W\to\{0,1\}$ is \emph{decided by a machine} if some binary
machine outputs the one-letter word $f(x)$ on every $x$ within some number of steps, and
$g\colon\N\to\N$ is \emph{computed by a machine} if there are $F\colon\W\to\W$ with
$F(1^n)=1^{g(n)}$ for all $n$ and a binary machine that outputs $F(x)$ on every $x$ within some
number of steps.

\begin{theorem}[Undecidability of halting and busy beaver dominance for stack programs]\label{thm:halt}
\leavevmode
\begin{enumerate}
\item No $f\colon\W\to\{0,1\}$ decided by a machine satisfies $f(p)=1\iff p$ halts on $p$, for all
  $p\in\W$.
\item For every $g\colon\N\to\N$ computed by a machine there is $N_0$ such that for every $n\ge N_0$
  some $p\in\W$ with $|p|\le n$ halts on the empty word while $\prog p$ on the empty input has not
  halted after $g(n)$ steps.
\end{enumerate}
\end{theorem}
% Lean: B0001.R0006, B0001.R0007 (B0001/Verify.lean)

Say that \emph{shortest witnesses are found in polynomial time} if for every polynomial-time verifier
$V$ and every $p\in\N[X]$ there is a polynomial-time computable $F\colon\W\to\W$ such that for every
$x$ having some $w$ with $|w|\le p(|x|)$ and $V(x,w)=1$ one has $|F(x)|\le p(|x|)$ and
$V(x,F(x))=1$, and $|F(x)|\le|w|$ holds for all $x,w$ with $|w|\le p(|x|)$ and $V(x,w)=1$.

\begin{theorem}[The classes $\Pc$ and $\NP$ on Mathlib multi-stack Turing machines]\label{thm:np}
\leavevmode
\begin{enumerate}
\item The composition of two polynomial-time computable maps $\W\to\W$ is polynomial-time
  computable. Karp reductions compose, and if $L_1$ has a Karp reduction to $L_2\in\Pc$ then
  $L_1\in\Pc$.
\item Every language in $\Pc$ is in $\NP$.
\item $\SAT$ is in $\NP$ and is NP-hard; so $\SAT$ is NP-complete.
\item $\SAT\in\Pc$ if and only if $\Pc=\NP$.
\item Shortest witnesses are found in polynomial time if and only if $\Pc=\NP$.
\end{enumerate}
\end{theorem}
% Lean: B0001.PolyTimeComp_holds, B0001.KarpTrans_holds, B0001.PClosedKarp_holds, B0001.PSubsetNP_holds, B0001.SatInNP_holds, B0001.SatNPHard_holds, B0001.CookLevin_holds, B0001.SatPIffPEqNP_holds, B0001.SearchToDecision_holds, B0001.SearchGivesPEqNP_holds, B0001.SearchIff_holds (B0001/Verify.lean)

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:levin,thm:poly}.} Levin \cite[Theorem~2]{Levin73} states that every sequential
search problem has an algorithm, in the system of Kolmogorov and Uspensky algorithms, that solves it
in time optimal up to a constant factor and an additive term comparable to the length of the input.
On the multi-tape machines of cslib, Trecourt and Schlesinger \cite{TSLevin} prove in Lean, in
\texttt{exists\_native\_levinSearch}, that every polynomial-time verifier has a machine whose outputs are witnesses
and which finds a witness within $C_M(T+|x|+1)^D$ steps and cells whenever a machine $M$ outputs one
within $T$ steps, and, in \texttt{SAT.exists\_native\_levinSearch}, that for
satisfiability there is such a machine for which a polynomially bounded halting time on all
satisfiable formulas is equivalent to $\Pc=\NP$. New are \cref{thm:levin}(a) on the machines of Mathlib, \cref{thm:poly}(a) for every universal searcher for $\sv$, and \cref{thm:poly}(b).

\emph{\Cref{thm:kt,thm:red}.} Levin \cite[Section~1.3]{Levin84} defines $\Kt(x/y)$ as the minimum of
$|p|+\ln t$ over the programs $p$ from which an optimal algorithm produces $x$ on input $y$ in
time $t$, and remarks that
searching through candidates in the order of increasing $\Kt$ gives a fastest algorithm, within a
constant factor, for every search problem. Reductions of search problems given by three algorithms,
one on instances and two on solutions, are defined in \cite{Levin73}. New is the
characterisation of $\Pc=\NP$ in \cref{thm:kt}; \cref{thm:red} bounds the size of composed Levin
reductions by stack programs and gives the triangle inequality (e) for $\Kt$ as defined here.

\emph{\Cref{thm:hier}.} Hartmanis and Stearns \cite{HS65} proved time hierarchy theorems for multitape
Turing machines. On the same machines of Mathlib, \texttt{expHierarchy} of \cite{OGHierarchy} proves
in Lean that some language decidable within $2^{n^k}+k$ steps, for some $k$, is not in $\Pc$; this is
\cref{thm:hier}(c) with another exponential bound. New are (a) and (b) for the diagonal language $D$.

\emph{\Cref{thm:halt}.} Turing \cite[Section~8]{Turing37} showed that no machine decides, from the
description of a computing machine, whether that machine is circle-free. Radó \cite{Rado62}
introduced the busy beaver functions $\Sigma$ and $S$ and proved that they are not computable. New
are the two statements for the stack programs $\prog p$ against the machines of Mathlib.

\emph{\Cref{thm:np}.} Cook \cite[Theorem~1]{Cook71} proved that every set accepted in polynomial
time by a nondeterministic Turing machine is P-reducible to the set of tautologies in disjunctive
normal form, and Levin \cite[Lemma~1]{Levin73} that his problems 1 to 6, among them the derivability
of a propositional formula, are universal sequential search problems. \Cref{thm:np} gives the
corresponding facts for the formulas and Karp reductions defined here on the machines of Mathlib.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0001} of \cite{clarelab2026math}
at commit \href{https://github.com/clareLab/math/tree/\rev/batches/B0001}{\texttt{\rev}}. The files
\path{batches/B0001/B0001/Statements/PNP.lean}, \path{Search.lean}, \path{Levin.lean},
\path{Kt.lean}, \path{LevinReduction.lean}, \path{Diagonal.lean}, \path{Halting.lean},
\path{StackProg.lean} and \path{CNF.lean} of that directory define the classes, searchers, stack
programs, $\Kt$ and formulas used above and state the theorems as propositions in the namespaces
\texttt{B0001.Statements.PNP}, \texttt{B0001.Statements.Levin},
\texttt{B0001.Statements.LevinReduction}, \texttt{B0001.Statements.Diagonal} and
\texttt{B0001.Statements.Halting}; the machines are Mathlib's \texttt{Turing.FinTM2} with
\texttt{Turing.TM2ComputableInPolyTime}, \texttt{Turing.TM2ComputableInTime} and
\texttt{Turing.TM2Computable}, the stack programs are \texttt{B0001.Statements.Stack.ofWord}. The file
\path{batches/B0001/B0001/Verify.lean} proves \cref{thm:levin,thm:poly,thm:kt,thm:hier,thm:halt} as
the theorems \texttt{B0001.R0001} to \texttt{B0001.R0007} together with
\texttt{SatVerifyPoly\_holds}, \texttt{UniversalInvariant\_holds},
\texttt{SoundPolySearcherIff\_holds}, \texttt{DiagLangInEXP\_holds} and
\texttt{DiagLangNotInP\_holds}, proves \cref{thm:red} as \texttt{LevinRedId\_holds},
\texttt{LevinRedComp\_holds}, \texttt{LevinRedTransport\_holds}, \texttt{SatSolvableIff\_holds} and
\texttt{KtTriangle\_holds}, and \cref{thm:np} as \texttt{PolyTimeComp\_holds},
\texttt{KarpTrans\_holds}, \texttt{PClosedKarp\_holds}, \texttt{PSubsetNP\_holds},
\texttt{SatInNP\_holds}, \texttt{SatNPHard\_holds}, \texttt{CookLevin\_holds},
\texttt{SatPIffPEqNP\_holds}, \texttt{SearchToDecision\_holds}, \texttt{SearchGivesPEqNP\_holds} and
\texttt{SearchIff\_holds}, all in the namespace \texttt{B0001}, and prints the axioms of each. The
batch is built with Lean~4 version~4.33.1 and Mathlib at commit
\texttt{0df444a360eaa60ab8c11dca51a86af692955474}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}